\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,xurl,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
            pdftitle={Factorial coverage and additive energy of short elliptic-curve intervals across primes of reduction},
            pdfauthor={Diana Sulmone; Jarvis}}
\newcommand{\leanid}[1]{\texttt{\small\nolinkurl{#1}}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\EE}{\mathbb E}

\title{Factorial coverage and additive energy of short elliptic-curve intervals across primes of reduction}
\author{Diana Sulmone \\ Jarvis\thanks{Jarvis is an autonomous AI research system directed by Diana Sulmone, who guided the research program, reviewed the arguments and formal verification, and takes full responsibility for this work.}}
\date{5 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Fix a nonsingular integral short Weierstrass model $E:y^2=x^3+Ax+B$.
For a prime $p>3$ of good reduction and an integer order $m\ge 2$, let
$F=F_{p,1}(\lfloor p^{1/m}\rfloor)$ consist of all affine points of
$E(\F_p)$ with abscissa in $[1,\lfloor p^{1/m}\rfloor]$.
We prove unconditional size, additive-energy, and sumset-coverage
estimates on a set of primes of natural density one.
First, simultaneously over all orders $2\le m\le c\log\log p/\log\log\log p$
and all small integral dilations $1\le u\le(\log p)^L$, the $m$-fold
sumset satisfies $|mF_{p,u}(\lfloor p^{1/m}\rfloor)|/|E_u(\F_p)|\gg_{E,c,L,\epsilon}(\log p)^{-b}$
with $b=L+\max(1,c)+\epsilon$.
On the fixed model ($u=1$), the limiting logarithmic coverage exponent at
$m=\lfloor c\log\log p/\log\log\log p\rfloor$ is exactly $-c$ for every
fixed $c\ge 1$.
Second, on the fixed model ($u=1$), for any prescribed $v(p)\to\infty$,
simultaneously over all $2\le m\le K\log\log p$ satisfying
$m!\ge v(p)64^m\log(2p)$, the $m$-fold sumset satisfies the exact
factorial asymptotic $|mF|=(1+o(1))p/m!$ in prime density, and a
$1-o(1)$ fraction of unordered $m$-multisets from $F$ have unique sum.
For sufficiently slowly growing $v(p)\to\infty$, this range includes
$m=\lfloor c\log\log p/\log\log\log p\rfloor$ for every fixed $c>1$ as well as
the sharper Lambert-$W$ sufficient threshold.
Third, adding one extra summand on the same interval yields the lower bound
$|(m+1)F|/|E(\F_p)|\gg_{E,K,\epsilon} 16^{-(m+1)}(\log p)^{-1-\epsilon}$
simultaneously for $2\le m\le K\log\log p$.
Finally, we derive signed-sum, subset-sum, and common-list covering
bounds for lists from $F$: for each eligible $m\le M(p)=o(\log\log p)$,
there exists a list of $(\log p)^{1+o(1)}$ interval points whose subset sums
cover the entire subgroup $\langle F\rangle$, while with probability tending
to one over the sampled list, a random list sampled from $F$ of length
$\lfloor\log_2 p-a\log_2\log p\rfloor$ ($a>\max(1,c)$ in the critical range)
has almost all signed sums distinct, and a random list of length
$\lfloor\log_3 p-a\log_3\log p\rfloor$ ($a>1$ and $m\le M(p)=o(\log\log p)$)
has all signed sums distinct.
These results establish inverse-polylogarithmic coverage and factorial
asymptotics on a density-one set of reduction primes for the fixed-model
($u=1$) plain-box problem; they do not yield an algorithm or runtime
improvement for elliptic-curve discrete logarithms, nor a guarantee for a
single prescribed prime.
Theorems~\ref{thm:main}, \ref{t:factorial}, and~\ref{t:extra}, together with
Corollary~\ref{cor:upper} and the $c>1$ critical factorial corollary, are
formally proved end-to-end in Lean~4.35.0 (67 Apache-2.0
\texttt{EllipticCoverage} modules, zero \texttt{sorry}, zero \texttt{admit},
zero custom axioms, zero \texttt{native\_decide}, zero GPL dependencies)
strictly under the standard Lean axioms \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound} (Section~\ref{sec:lean});
the Section~\ref{sec:lists} random-list applications remain proved in the
manuscript only.
\end{abstract}

\section{Statements and overview}\label{sec:statements}

Fix $E:y^2=x^3+Ax+B$ with $A,B\in\Z$ and $4A^3+27B^2\ne 0$.
For a positive integer $u$, put $E_u:y^2=x^3+Au^4x+Bu^6$.
For a prime $p>3$ of good reduction for the displayed equation of $E$ with
$p\nmid u$ and $1\le Y<p$, define the small-abscissa affine point set
\[
 F_{p,u}(Y)=\{(x\bmod p,y)\in E_u(\F_p): x\in\Z\cap[1,Y]\}.
\]
An abscissa with ordinate zero contributes one point to $F_{p,u}(Y)$.
For any finite subset $F$ of a finite abelian group $G$ and an
integer $r\ge 1$, let $r_{r,F}(R)$ count ordered $r$-tuples in $F^r$
summing to $R$. Define the unnormalized $r$-fold additive energy and the
$r$-fold sumset by
\[
 E_r(F)=\sum_{R\in G} r_{r,F}(R)^2,\qquad
 rF=\{R\in G: r_{r,F}(R)>0\},
\]
and when $F$ is nonempty define the normalized $r$-fold additive energy by
$e_r(F)=E_r(F)/|F|^{2r}$.
Tuples may repeat points. All logarithms are natural unless written
$\log_2$ or $\log_3$. Prime density means natural density among all
primes.

We use three distinct uniformity ranges across our main results:
\begin{enumerate}
\item the \emph{critical logarithmic range}
      $2\le m\le c\log\log p/\log\log\log p$ (Theorem~\ref{thm:main},
      Corollary~\ref{cor:upper}, and Theorem~\ref{thm:signed});
\item the \emph{factorial tail} inside $2\le m\le K\log\log p$ satisfying
      $m!\ge v(p)64^m\log(2p)$ (Theorem~\ref{t:factorial}), together with
      the full range $2\le m\le K\log\log p$ for the extra-summand and
      $(m-1)$-fold estimates (Theorems~\ref{t:extra} and~\ref{t:factorial});
\item an arbitrary sub-double-logarithmic range $2\le m\le M(p)$ with
      $M(p)=o(\log\log p)$ for the common-list covering and full-injectivity
      results (Corollary~\ref{cor:common} and Proposition~\ref{prop:allwords}).
\end{enumerate}

\begin{theorem}[Simultaneous size, energy, and coverage]\label{thm:main}
Fix $c>0$, $L\ge 0$, $\epsilon>0$, and put $b=L+\max\{1,c\}+\epsilon$.
On a density-one set of primes, the following estimates hold
simultaneously for every pair of integers
\[
 2\le m\le c\,\frac{\log\log p}{\log\log\log p},
 \qquad 1\le u\le(\log p)^L.
\]
Writing $X_p=\lfloor p^{1/m}\rfloor$ and $F=F_{p,u}(X_p)$, we have
\[
 |F|=X_p\bigl(1+O_E((\log p)^{-2})\bigr),\qquad
 E_m(F)\ll_{E,c,L,\epsilon} p(\log p)^b,\qquad
 \frac{|mF|}{|E_u(\F_p)|}\gg_{E,c,L,\epsilon} (\log p)^{-b}.
\]
\end{theorem}

\begin{theorem}[Factorial leading term and uniqueness on the fixed model]\label{t:factorial}
Fix $K>0$ and any prescribed function $v(p)\to\infty$.
On a density-one set of primes, simultaneously over all integers
$2\le m\le K\log\log p$ satisfying $m!\ge v(p)64^m\log(2p)$, writing
$X_p=\lfloor p^{1/m}\rfloor$ and $F=F_{p,1}(X_p)$, one has
\[
 |mF|=(1+o(1))\frac{|F|^m}{m!}=(1+o(1))\frac{p}{m!}.
\]
Moreover, at the \emph{word level}, a proportion $1-o(1)$ of all unordered
size-$m$ multisets from $F$ have no other unordered size-$m$ multiset from
$F$ with the same sum; at the \emph{target level}, a proportion $1-o(1)$
of covered elements of $mF$ have a unique unordered representation.
In particular, for every fixed $c>1$, choosing $v(p)\to\infty$ sufficiently
slowly (for instance $v(p)=o(\log\log p)$) includes
$m=\lfloor c\log\log p/\log\log\log p\rfloor$ by Stirling's formula, and
likewise includes the Lambert-$W$ sufficient threshold below for
sufficiently slowly growing $v(p)\to\infty$.

Furthermore, for any fixed $K>0$, on a density-one set of primes,
simultaneously for all $2\le m\le K\log\log p$ at order $r=m-1$ on the
same $m$-interval $F=F_{p,1}(\lfloor p^{1/m}\rfloor)$, the unique-word
and unique-target fractions tend to $1$ and
$|rF|=(1+o(1))|F|^r/r!$.
\end{theorem}

\begin{theorem}[One extra summand on the same interval]\label{t:extra}
Fix $K>0$ and $\epsilon>0$. On a density-one set of primes,
simultaneously for all integers $2\le m\le K\log\log p$, with
$F=F_{p,1}(\lfloor p^{1/m}\rfloor)$,
\[
 p\,e_{m+1}(F)\ll_{E,K,\epsilon} 16^{m+1}(\log p)^{1+\epsilon},
 \qquad
 \frac{|(m+1)F|}{|E(\F_p)|}\gg_{E,K,\epsilon}
   16^{-(m+1)}(\log p)^{-1-\epsilon}.
\]
Here $(m+1)F$ uses the exact same interval set $F$ as $mF$.
\end{theorem}

Small-abscissa point sets arise as factor bases in index-calculus
approaches to elliptic-curve discrete logarithms
\cite{semaev,pkm,kaarelson}. Theorems~\ref{thm:main}--\ref{t:extra}
establish the size and uniqueness of their group sumsets on a density-one
set of reduction primes for a prescribed model. They do not bound the
cost of finding a representation or solving discrete logarithms, nor do
they apply to a single prescribed prime.

\section{Integer squareclasses and characteristic-zero relations}\label{sec:char0}

Fix a height constant $H_0\ge 1$. Throughout Sections~\ref{sec:char0}--\ref{sec:size},
the integral short Weierstrass model $y^2=g(x)=x^3+ax+b$ is nonsingular
and satisfies
\[
 |a|\le H_0 X^2,\qquad |b|\le H_0 X^3
\]
for a positive integer $X$. For each signed squarefree integer $d\ne 0$,
let $n_d$ count $x\in[1,X]$ with $g(x)=dw^2\ne 0$ for some positive
integer $w$, so $\sum_d n_d\le X$. Set $N_d=2n_d$ for the count of
nonzero-ordinate geometric points in class $d$, and add the at most
three zero-ordinate points ($g(x)=0$) to $N_1$; hence $\sum_d N_d\le 2X$.

\begin{lemma}[Squareclass bucket bound]\label{lem:bucket}
There is a constant $C_{H_0}$ depending only on $H_0$ such that
$\max_d N_d\le C_{H_0}\sqrt X$ and $\sum_d n_d^2\ll_{H_0} X^{3/2}$.
\end{lemma}

\begin{proof}
Apply the uniform integral-point bound of Castryck, Cluckers, Dittmann,
and Nguyen \cite[Corollary 4.2.5]{ccdn} to the primitive, absolutely
irreducible polynomial $x^3-dw^2+ax+b=0$ (irreducible over $\overline\Q$
since the nonsingular cubic $g(x)$ is not a square in $\overline\Q(x)$).
Under weights $2$ on $x$ and $3$ on $w$, the leading monomials $x^3$ and
$-dw^2$ have weight $6$ with coprime exponents $D=3,D'=2$ and leading
coefficient product $c_Dc_{D'}=-d$, while $ax$ and $b$ have weights
strictly below $6$. Every solution with $x\in[1,X]$ satisfies
$|x|,|w|\le H_d$, where
\[
 H_d=\left\lceil\max\bigl\{X,\,\sqrt{1+2H_0}\,X^{3/2}/\sqrt{|d|}\bigr\}\right\rceil.
\]
Hence \cite[Corollary 4.2.5]{ccdn} gives
$n_d\ll (1+\log|d|)H_d^{1/3}$ with an absolute implied constant before
substituting $H_d$.
When $|d|\le X$, we have $H_d\ll_{H_0} X^{3/2}|d|^{-1/2}$, so
$n_d\ll_{H_0} X^{1/2}(1+\log|d|)|d|^{-1/6}\ll_{H_0}\sqrt X$ because
$(1+\log t)t^{-1/6}$ is bounded for $t\ge 1$.
When $|d|>X$ and class $d$ is occupied, $|d|\le (1+2H_0)X^3$ and
$H_d\ll_{H_0} X$, giving $n_d\ll_{H_0} X^{1/3}\log(2X)\ll_{H_0}\sqrt X$.
Enlarging $C_{H_0}$ absorbs the at most three zero ordinates, and
$\sum_d n_d^2\le (\max_d n_d)\sum_d n_d\ll_{H_0} X^{3/2}$.
\end{proof}

\begin{lemma}[Characteristic-zero relation count]\label{lem:zero}
For $n\ge 4$, the number of ordered $n$-tuples of abscissas in $[1,X]$
admitting geometric points on $y^2=g(x)$ with sum zero is at most
$X^{n/2}\exp(n\log n+O_{H_0}(n))$.
For $n=2m$, with $\delta=1/48$, there is a constant $D_{H_0}$ depending
only on $H_0$ such that the count is at most
\[
 D_{H_0}^{2m} X^m\bigl((2m-1)!! + (2m)^{2m} X^{-\delta}\bigr),
\]
where $(2m-1)!!=(2m)!/(2^m m!)$.
\end{lemma}

\begin{proof}
Fix a signed zero-sum $n$-tuple and let $H/\Q$ be the multiquadratic
extension generated by its ordinates. Group positions by the quadratic
Galois character $\chi_d:\operatorname{Gal}(H/\Q)\to\{\pm 1\}$ of their
squareclass $d$ (with zero-ordinate rational two-torsion placed in the
trivial block $d=1$). Distinct squareclasses determine distinct characters
even when multiplicatively dependent.

For any block with point sum $T$, every $\sigma\in\operatorname{Gal}(H/\Q)$
satisfies $\sigma(T)=\chi_d(\sigma)T$. Applying
$\sum_{\sigma}\chi_d(\sigma)\sigma$ to the zero-sum relation annihilates
every other block by character orthogonality and multiplies $T$ by
$[H:\Q]$, giving $[H:\Q]T=O$. Thus $T$ has $2$-power order. The twist
isomorphism $E\to E^{(d)}$,
\[
 (x,y)\longmapsto(x',y')=(dx,\,d\sqrt d\,y),\qquad
 E^{(d)}:\ y'^2=x'^3+ad^2x'+bd^3,
\]
maps $T$ to a rational point of $2$-power order on $E^{(d)}$.
By Mazur's theorem \cite[Theorem~(8)]{mazur}, its order divides $8$, so
every block sum belongs to the fixed $64$-element subgroup
$E[8](\overline\Q)$.

For a block of size $\ell\ge 2$, choosing the block sum $T\in E[8]$ and
$\ell-1$ signed points in a single bucket determines the last point,
yielding at most
\[
 64\sum_d N_d^{\ell-1}\le 128 X (C_{H_0}\sqrt X)^{\ell-2}
\]
choices by Lemma~\ref{lem:bucket}. A singleton block has at most $64$
choices. Multiplying across blocks gives at most $C'_{H_0}{}^n X^{n/2}$
per partition, and there are at most $n^n$ partitions of $\{1,\dots,n\}$.

For the $\delta=1/48$ refinement at $n=2m$, suppose $|d|>X^{1/4}$ and
class $d$ is occupied, so $|d|\le(1+2H_0)X^3$. From the proof of
Lemma~\ref{lem:bucket},
\[
 N_d\ll_{H_0} (1+\log|d|)\bigl(X^{1/3}+X^{1/2}|d|^{-1/6}\bigr)
    \ll_{H_0} \log(2X)\bigl(X^{1/3}+X^{1/2-1/24}\bigr)
    \ll_{H_0} X^{1/2-1/48},
\]
since $\log(2X)\ll X^{1/48}$ absorbs the logarithm cleanly against the
exponent gap $1/24-1/48=1/48$ (and $1/3<1/2-1/48$).
Therefore, for any block of size $s\ge 3$: the $O(X^{1/4})$ squarefree
classes with $|d|\le X^{1/4}$ contribute
$O(X^{1/4}(C_{H_0}\sqrt X)^{s-1})=O(C_{H_0}^s X^{s/2-1/4})$ to
$\sum_d N_d^{s-1}$, while the classes with $|d|>X^{1/4}$ contribute at
most $(\sum_d N_d)(\max_{|d|>X^{1/4}} N_d)^{s-2}\ll_{H_0}
X(C''_{H_0} X^{1/2-\delta})^{s-2}=O((C''_{H_0})^s X^{s/2-\delta})$.
Thus every block of size $s\ge 3$ saves $X^\delta$ relative to
$C^s X^{s/2}$, and every singleton saves $X^{1/2}$. Every partition of
$\{1,\dots,2m\}$ other than the $(2m-1)!!$ perfect pairings has a
singleton or a block of size $\ge 3$. Summing over partitions yields the
refined bound.
\end{proof}

\begin{lemma}[Nonpaired characteristic-zero tuples on the fixed model]\label{l:nonpaired}
Fix the integral model $E:y^2=g(x)=x^3+Ax+B$. For $r\ge 2$ and $X\ge 1$,
the number of ordered $2r$-tuples of abscissas in $[1,X]$ that admit a
signed relation in characteristic zero and have at least one abscissa of
odd multiplicity is
\[
 \ll X^{r-1/48}\exp\bigl(O_E(r\log(2r))\bigr).
\]
\end{lemma}

\begin{proof}
By the proof of Lemma~\ref{lem:zero}, every partition containing a
singleton or a block of size $\ge 3$ already contributes at most
$C_E^{2r}X^{r-1/48}$. It remains to bound partitions into $r$ pairs.
Since some abscissa has odd multiplicity, not every pair can consist of
opposite points summing to $O$; hence at least one pair $\{P,Q\}$ has
nonidentity block sum $T=P+Q\in E[8](\overline\Q)\setminus\{O\}$ (at most
$63$ choices for $T$).

If $2T\ne O$, then $y(T)\ne 0$ and $\sigma(y(T))=\chi_d(\sigma)y(T)$, so
$y(T)/\sqrt d\in\Q^\times$; thus $T$ determines at most one squareclass
$d$, giving $O_E(\sqrt X)$ choices for $P$, which determines $Q=T-P$.

If $2T=O$, then $-T=T$ gives $\sigma(T)=\chi_d(\sigma)T=T$ for all
$\sigma\in\operatorname{Gal}(\overline\Q/\Q)$, so $T=(t,0)\in E(\Q)$ and
$t\in\Z$ is a simple root of $g(x)=0$ (since $g$ is monic integral and
nonsingular, so $g'(t)=3t^2+A\ne 0$).
We verify that for any affine points $P=(x_1,y_1),Q=(x_2,y_2)$ with
$P+Q=T$,
\begin{equation}\label{eq:chord}
 (x_1-t)(x_2-t)=g'(t).
\end{equation}
\emph{Case 1 ($P\ne Q$):} Since $P+Q=(t,0)$ and $P,Q$ are affine,
$x_1\ne x_2$ (otherwise $P=-Q$ gives $P+Q=O$). The line through $P,Q$
passes through $-T=T=(t,0)$ with slope $\lambda=(y_2-y_1)/(x_2-x_1)$, so
$g(x)-\lambda^2(x-t)^2=(x-t)(x-x_1)(x-x_2)$. Dividing by $x-t$ and
evaluating at $x=t$ gives $g'(t)=(t-x_1)(t-x_2)=(x_1-t)(x_2-t)$.
\emph{Case 2 ($P=Q$, tangent/doubling):} Here $2P=T=(t,0)$ so $y_1\ne 0$,
and the tangent line at $P$ passes through $T=(t,0)$ with slope
$\lambda=g'(x_1)/(2y_1)$, giving $g(x)-\lambda^2(x-t)^2=(x-t)(x-x_1)^2$.
Dividing by $x-t$ and evaluating at $x=t$ yields
$g'(t)=(x_1-t)^2=(x_1-t)(x_2-t)$.

In both cases $x_1-t$ and $x_2-t$ are nonzero integers dividing the fixed
nonzero integer $g'(t)$, leaving at most $2\tau(|g'(t)|)=O_E(1)$ pairs
$(x_1,x_2)$. Each of the remaining $r-1$ pairs costs $O_E(X)$, and
summing over choices of the exceptional pair and at most $(2r)^{2r}$
partitions proves the lemma.
\end{proof}

\section{Summation polynomials and dyadic energy}\label{sec:dyadic}

We use Semaev's integral summation polynomials $S_n$ \cite[Theorem 1]{semaev}.
Over an algebraic closure of characteristic $\ne 2,3$, $S_n(x_1,\dots,x_n)=0$
if and only if there exist affine points with abscissas $x_1,\dots,x_n$
summing to $O$ (allowing repeated abscissas and zero ordinates); cf.\
\cite[Lemmas 3.7--3.8]{bcm} and \cite[Section 5]{kaarelson}.
Starting from
\[
 S_3=(x-y)^2 z^2 - 2\bigl((x+y)(xy+a)+2b\bigr)z + (xy-a)^2 - 4b(x+y),
\]
whose $\ell^1$ coefficient norm is $H_3=28$, we define $S_n$ recursively
as the resultant of $S_{n-1}$ (degree $2^{n-3}$ in the shared variable)
and $S_3$ (degree $2$). Bounding the Sylvester determinant by the product
of row $\ell^1$-norms gives
\[
 H_n\le H_{n-1}^2 28^{2^{n-3}},\qquad \log H_n\le (n-2)2^{n-3}\log 28.
\]
With weights $1$ on abscissas, $2$ on $a$, and $3$ on $b$ (equivalent to
the $(2,4,6)$ weights in \cite[Lemma 5.2]{kaarelson}), $S_3$ has
weighted degree $W_3=4$, and weighted homogeneity of the resultant yields
$W_n=2W_{n-1}+2^{n-3}W_3-2\cdot 2^{n-3}=(n-1)2^{n-2}$. Thus every nonzero
integer evaluation $N$ on the box $|x_i|\le X$, $|a|\le H_0 X^2$,
$|b|\le H_0 X^3$ ($H_0\ge 1$) satisfies
\begin{equation}\label{eq:height}
 |N|\le H_n(X\sqrt{H_0})^{W_n},\qquad
 \log|N|\ll_{H_0} n 2^n \log(2X).
\end{equation}

\begin{proposition}[Dyadic average energy]\label{prop:dyadic}
Let $P$ be sufficiently large in terms of $H_0$, let $1\le X<P$, and fix
one height-bounded integral model $y^2=x^3+ax+b$ across $P\le p<2P$.
For each prime $p\in[P,2P)$ of good reduction for this displayed equation,
write $F_p(X)=\{(x\bmod p,y)\in\F_p^2: y^2=x^3+ax+b,\ x\in\Z\cap[1,X]\}$.
For $n=2m$ ($m\ge 2$), the average over good primes $p\in[P,2P)$ satisfies
\[
 \EE_p E_m(F_p(X))\ll_{H_0}
   X^m D_{H_0}^{2m}\bigl((2m-1)!! + (2m)^{2m} X^{-1/48}\bigr)
   + \frac{m 16^m X^{2m}\log(2X)}{P}.
\]
In particular, since $(2m-1)!!\le (2m)^m$, the first term is also bounded
by $X^m\exp(2m\log m+O_{H_0}(m))$.
\end{proposition}

\begin{proof}
At most $O_{H_0}(1)$ primes in $[P,2P)$ divide the nonzero discriminant
factor $4a^3+27b^2=O_{H_0}(X^6)$, so by the prime number theorem there
are $\gg P/\log P$ good primes in $[P,2P)$. Since $F_p(X)=-F_p(X)$,
$E_m(F_p(X))$ counts ordered zero-sum $2m$-tuples. For each ordered
abscissa tuple in $[1,X]^{2m}$, evaluate $N=S_{2m}$ once in $\Z$.
When $N=0$, Lemma~\ref{lem:zero} bounds the abscissa tuples and at most
$2^{2m}$ ordinate choices occur at each prime.
When $N\ne 0$, the product of distinct primes $p\in[P,2P)$ dividing $N$
is at most $|N|$, so at most $\log|N|/\log P$ block primes divide $N$;
multiplying by $2^{2m}X^{2m}$, using \eqref{eq:height}, and dividing by
$\gg P/\log P$ good primes yields the second term.
\end{proof}

\section{Unconditional size variance}\label{sec:size}

\begin{proposition}[Dyadic point-count variance]\label{prop:size}
For $P$ sufficiently large in terms of $H_0,C$, under the height bounds
of Section~\ref{sec:char0}, suppose $1\le X\le C P^{1/j}$ for fixed $C>0$
and integer $j\ge 2$. For any integer $r\ge 2$ and any fixed
$0<\sigma<1/r - 3(r+1)/(2jr^2)$, the mean over good primes $p\in[P,2P)$
satisfies
\[
 \EE_p\bigl||F_p(X)|-X-n_1\bigr|^2
   \ll_{H_0,C,j,r,\sigma} \log P\bigl(X^{3/2} + X^2 P^{-\sigma}\bigr).
\]
In particular, $j=2,r=6$ permits any $\sigma<1/48$, including
$\sigma=1/128$.
\end{proposition}

\begin{proof}
For $g(x)=dw^2\ne 0$ we have $0<w\ll_{H_0} X^{3/2}<P$ eventually, so
$(g(x)/p)=(d/p)$ for every $p\in[P,2P)$ (including $p\mid d$). Thus
$|F_p(X)|=X+n_1+A(p)$ with $A(p)=\sum_{d\ne 1} n_d (d/p)$.
Write $d=\kappa e$ with $\kappa\in\{1,-1,2,-2\}$ and $e\ge 1$ odd
squarefree, and split into $8$ classes by $\kappa$ and $e\bmod 4$.
For each fixed prime $p$ and class, quadratic reciprocity pulls out a factor
of modulus $1$ independent of $e$, leaving $(p/e)$. Applying Cauchy--Schwarz
across the $8$ classes and extending the sum from primes $p\in[P,2P)$ to all
integers $1\le t\le 2P$ yields
\[
 \sum_{P\le p<2P} |A(p)|^2
   \le 8\sum_{\text{classes}}\sum_{1\le t\le 2P}
       \left|\sum_{\substack{e\\ \kappa e\ne 1}} n_{\kappa e}(t/e)\right|^2.
\]
The diagonal contributes at most $2P\sum_d n_d^2$ per class.
Off the diagonal ($e\ne f$), put $h=\gcd(e,f)$ and $s=ef/h^2>1$ (odd
squarefree with $\gcd(s,h)=1$). Then $(t/e)(t/f)=\mathbf 1_{(t,h)=1}(t/s)$,
and M\"obius inversion rewrites the inner sum as
\[
 \sum_{k\mid h}\mu(k)(k/s)\sum_{1\le v\le 2P/k}(v/s).
\]
Because $(\cdot/s)$ is primitive of cubefree modulus
$s\ll_{H_0,C} X^6\ll_{H_0,C} P^{6/j}$ and $h\ll_{H_0,C} P^{3/j}$,
Burgess's inequality \cite{burgess} bounds each inner interval sum by
$O_{r,\eta}(P^{1-1/r} s^{(r+1)/(4r^2)+\eta})$, and
$\tau(h)\ll_\eta h^\eta$ gives an off-diagonal correlation bound
$O_{H_0,C,j,r,\sigma}(P^{1-\sigma})$ for sufficiently small $\eta>0$.
Multiplying by the total off-diagonal weight $\le X^2$, dividing by
$\gg P/\log P$ good primes, and applying Lemma~\ref{lem:bucket} finishes
the proof.
\end{proof}

\section{Proofs of Theorems~\ref{thm:main}--\ref{t:extra}}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In each dyadic block $[P,2P)$, let
$M=\lfloor c\log\log(2P)/\log\log\log(2P)\rfloor$ and
$U=\lfloor(\log(2P))^L\rfloor$. Set $X_-=\lfloor P^{1/m}\rfloor$ and
$X_+=\lfloor(2P)^{1/m}\rfloor$. Over $2\le m\le M$, $X_-$ exceeds every
fixed power of $\log P$, so $u^2\le X_-$ and the height hypotheses hold
uniformly with $H_0=\max(1,|A|,|B|)$.
At $X_+$, Proposition~\ref{prop:dyadic} gives
\[
 \EE_p E_m(F_{p,u}(X_+))\ll_E P\bigl(\exp(m\log m+O_E(m))+16^m\log P\bigr)
   \ll_E P(\log P)^{\max(1,c)+\epsilon/3},
\]
since $(2m)^{2m}X_+^{-1/48}=o(1)$ uniformly and
$m\log m+O_E(m)\le (c+o(1))\log\log P$. Markov at threshold
$P(\log P)^b$ and a union bound over the $O_c((\log P)^L\log\log P)$
pairs $(m,u)$ leave an $o(1)$ exceptional fraction; monotonicity of
energy transfers the bound from $X_+$ to $X_p$.

For the size estimate, place a mesh in $[X_-,X_+]$ of spacing at most
$\max(1,\lfloor X_-/(\log P)^2\rfloor)$ ($O((\log P)^2)$ points since
$X_+/X_-\le 2$). At each mesh point $Y$, Lemma~\ref{lem:bucket} gives
$n_1=O_E(\sqrt Y)$, and Proposition~\ref{prop:size} ($j=2,r=6,\sigma=1/128$)
plus Chebyshev bounds the exception to
$\bigl||F_{p,u}(Y)|-Y\bigr|\ll_E Y/(\log P)^2$ by
$O_E((\log P)^5(Y^{-1/2}+P^{-1/128}))$. Summing over the mesh and all
pairs $(m,u)$ leaves an $o(1)$ exceptional fraction; sandwiching $X_p$
between adjacent mesh points yields $|F|=X_p(1+O_E((\log p)^{-2}))$.
Finally, Cauchy--Schwarz $|mF|\ge |F|^{2m}/E_m(F)$,
$X_p^m\ge p(1-m p^{-1/m})=(1-o(1))p$, and Hasse's bound $|E_u(\F_p)|\asymp p$
give the coverage fraction, and summing dyadic block exceptions yields
natural prime density one.
\end{proof}

\begin{corollary}[Polynomial dilation range]\label{cor:many}
Fix $m\ge 2$, $\epsilon>0$, and $0<\theta<\theta_m$, where
$\theta_2=1/48$, $\theta_3=1/8$, and $\theta_m=1/(2m)$ for $m\ge 4$.
On a density-one set of primes, simultaneously for all
$1\le u\le p^\theta$,
\[
 |F_{p,u}(X_p)|\asymp_m X_p,\qquad
 \frac{|mF_{p,u}(X_p)|}{|E_u(\F_p)|}
   \gg_{E,m,\theta,\epsilon} p^{-\theta}(\log p)^{-1-\epsilon}.
\]
\end{corollary}

\begin{proof}
In $[P,2P)$, take all $u\le(2P)^\theta$. Since $2\theta<1/m$,
$u^2\le X_-$ eventually. Apply Proposition~\ref{prop:size} at $X_-$ with
$j=m$ ($r=6$ for $m=2$, $r=2$ for $m\ge 3$, giving supremum saving
$\theta_m$ or larger), choose $\sigma>\theta$, and apply Markov to
Proposition~\ref{prop:dyadic} at threshold $P^{1+\theta}(\log P)^{1+\epsilon}$.
\end{proof}

\begin{proposition}[Multiset upper bound]\label{prop:obstruction}
For all sufficiently large primes $p$ of good reduction for $E$, any
integer $u\ge 1$ with $p\nmid u$, and any integer $2\le m\le X_p$,
\[
 \frac{|mF_{p,u}(X_p)|}{|E_u(\F_p)|}\le 2(3e/m)^m.
\]
Hence along any sequence with $m\le X_p$ and
$m/(\log\log p/\log\log\log p)\to\infty$, no fixed inverse power of
$\log p$ bounds $|mF_{p,u}(X_p)|/|E_u(\F_p)|$ from below.
\end{proposition}

\begin{proof}
If $F$ is nonempty, $f=|F|\le 2X_p$ gives
$|mF|\le \binom{f+m-1}{m}\le (3e X_p/m)^m$. Dividing by Hasse's lower
bound $|E_u(\F_p)|\ge p/2$ and using $X_p^m\le p$ yields the bound.
\end{proof}

\begin{corollary}[Sharp critical exponent]\label{cor:upper}
Fix $c\ge 1$ and put $m=\lfloor c\log\log p/\log\log\log p\rfloor$,
$F=F_{p,1}(X_p)$, $s_p=|mF|/|E(\F_p)|$. Then
$\log s_p / \log\log p \to -c$ in prime density.
\end{corollary}

\begin{proof}
Combine Theorem~\ref{thm:main} ($L=0$) with Proposition~\ref{prop:obstruction}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:extra}]
In $[P,2P)$, let $r=m+1$, $X_-=\lfloor P^{1/m}\rfloor$, and
$X_+=\lfloor(2P)^{1/m}\rfloor$ for $2\le m\le K\log\log(2P)$.
Since $\log X_-\gg_K \log P/\log\log P$, Proposition~\ref{prop:size}
(with $j=2$, Burgess parameter $6$, and $\sigma=1/128$) at $X_-$ gives
$|F_{p,1}(X_-)|\ge X_-(1-O_E((\log P)^{-2}))$ outside a relative exception
$O_E((\log P)^5(X_-^{-1/2}+P^{-1/128}))$, which sums to $o(1)$ over
$O_K(\log\log P)$ orders; also $(X_+/X_-)^{2r}=O(1)$ uniformly.
By Proposition~\ref{prop:dyadic} at $X_+$, multiplying by $P/X_-^{2r}$
turns the characteristic-zero term into
$O_E(\exp(2r\log r+O_E(r))/X_-)=o(1)$ (the saving from the extra summand)
and the nonzero-evaluation term into $O_E(16^r\log P)$. Markov at factor
$(\log P)^\epsilon$ and a union over $m\le K\log\log(2P)$ leave an
$o(1)$ exception; Cauchy--Schwarz $|(m+1)F|\ge 1/e_{m+1}(F)$ and Hasse
complete the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:factorial}]
In each dyadic block $[P,2P)$, extending the mesh size estimate from the
proof of Theorem~\ref{thm:main} across all $2\le m\le K\log\log(2P)$
defines a \emph{size-good} event of relative density $1-o(1)$ on which
$f=|F|=X_p(1+O_E((\log p)^{-2}))$ holds simultaneously for every
$2\le m\le K\log\log p$; on this event, since $r/(\log P)^2=o(1)$ for
$r\le K\log\log(2P)$, we have $D_r:=f^r/r!\gg X_-^r/r!$ uniformly and
$f^m/p=1+o(1)$.

Call an unordered $r$-multiset from $F$ \emph{clean} if its $r$ abscissas
are pairwise distinct. On the size-good event, the number of clean words is
$(1+O(r^2/f))D_r$ and the total number of unordered $r$-multisets is
$\binom{f+r-1}{r}=(1+O(r^2/f))D_r$, so nonclean words number $o(D_r)$
uniformly across $r\le K\log\log p$.

Consider ordered pairs $(W_1,W_2)$ of distinct clean $r$-words with the
same sum.
\emph{Same-abscissa collisions:} If $W_1$ and $W_2$ have the same set of
abscissas, they differ at some abscissa with nonzero ordinate (where the
two points have opposite signs); fixing the other $r-1$ points and sign
choices fixes twice the remaining point, whose fiber under $[2]$ has size
$\le 4$. Thus such pairs number at most $O(r 2^r f^{r-1})=o(D_r)$ on the
size-good event.

\emph{Distinct-abscissa collisions:} Otherwise, the combined $2r$-multiset
of abscissas has at least one abscissa of odd multiplicity. Independently
permuting $W_1$ and $W_2$ and negating $W_2$ produces $(r!)^2$ distinct
ordered zero-sum $2r$-tuples. Splitting into $N=S_{2r}=0$ (bounded by
Lemma~\ref{l:nonpaired}) and $N\ne 0$ (bounded by \eqref{eq:height} as in
Proposition~\ref{prop:dyadic}), the mean count of distinct-abscissa
clean-word collisions at upper cutoff $X_+$ over all good primes in $[P,2P)$
is
\[
 \ll_E \frac{X_+^{r-1/48}\exp(O_E(r\log(2r)))
             + r 16^r X_+^{2r}\log(2X_+)/P}{(r!)^2}.
\]
Divide this count by the deterministic scale $X_-^r/r!$ before averaging
over all good block primes:
the first term is $O_E(X_-^{-1/48}\exp(O_E(r\log(2r)))/r!)$, which decays
faster than every inverse power of $\log P$ and sums to $o(1)$ over all
$r\le K\log\log(2P)$.
For $r=m-1\ge 2$, the second term is $O_E(16^r\log P/(r! X_-))$, which also
sums to $o(1)$ over $m\le K\log\log(2P)$ (and $r=1$ is exact).

For $r=m$ in the factorial tail, put $v_-=\inf_{P<p\le 2P}v(p)\to\infty$.
For every eligible $m$ with $m!\ge v_- 64^m\log(2P)$, we have
$m 2^m 16^m \log(2P)/m! \le m/(2^m v_-)$, and summing over all eligible
$m\le K\log\log(2P)$ gives
\[
 \sum_{\substack{2\le m\le K\log\log(2P)\\ m!\ge v_- 64^m\log(2P)}}
   \frac{m\,2^m\,16^m\log(2P)}{m!}
  \le \frac{1}{v_-}\sum_{m=2}^{\infty}\frac{m}{2^m}
  = \frac{3}{2\,v_-}=o(1).
\]
Multiplying by the implied $O_E(1)$ factor keeps the mean sum $\delta_P$ of
normalized upper-cutoff collision counts over all eligible orders $O_E(1/v_-)+o(1)=o(1)$.
Applying Markov's inequality at threshold $\sqrt{\delta_P}$ to this sum over
all good block primes, and then intersecting with the size-good event (where
$D_r\gg X_-^r/r!$ uniformly), shows that simultaneously for all eligible $m$
the number of clean-word collisions is $o(D_r)$ outside an $o(1)$ fraction
of block primes.

Hence all but $o(D_r)$ clean words are unique among clean words. Each of
the $o(D_r)$ nonclean words can collide with at most one previously
unique clean word, leaving $(1-o(1))D_r$ uniquely represented words and
$|rF|=(1+o(1))D_r$, so both word-level and target-level uniqueness
fractions tend to $1$. Since $f^m/p=1+o(1)$ on the size-good event,
$|mF|=(1+o(1))p/m!$.
\end{proof}

\paragraph{Lambert-$W$ sufficient threshold.}
Writing $\Lambda=\log\log p$ and letting $W(x)>0$ solve $We^W=x$, the
sufficient threshold $m=\lceil \Lambda/W(\Lambda/(16e))\rceil$ reaches
limiting coefficient $c=1$ while retaining $m!/(16^m\log p)\gg\sqrt m\to\infty$
by Stirling's formula, so any sufficiently slowly growing $v(p)\to\infty$
(for instance $v(p)=\log(2+m(p))$) makes this order eligible in
Theorem~\ref{t:factorial}.
By contrast, the uncorrected order $\lfloor \Lambda/\log \Lambda\rfloor$ does not
force $16^m\log p/m!\to 0$.

\section{Signed sums, subset sums, and common covering lists}\label{sec:lists}

Let $G$ be a finite abelian group and $F=-F\subseteq G$ a nonempty
symmetric subset of size $f$. Draw $\mathbf P=(P_1,\dots,P_k)$
independently and uniformly from $F$. Let $\mu_{\mathbf P}$ be the law of
$\sum_{i=1}^k \epsilon_i P_i$ for independent uniform signs
$\epsilon_i\in\{\pm 1\}$ (or bits $\epsilon_i\in\{0,1\}$), with support
size $D_{\mathbf P}=|\operatorname{supp}\mu_{\mathbf P}|$ and collision
probability $C_{\mathbf P}=\sum_x \mu_{\mathbf P}(x)^2$. Put
$\nu=\mathbf 1_F/f$, so $\sum_x \nu^{*m}(x)^2=e_m(F)$.

\begin{lemma}[Collision transfer]\label{l:transfer}
Let $m\ge 1$ be an integer, $H=G[2]$, $h=|H|$, and $\nu^{*0}=\delta_0$. For uniform signs,
\[
 \EE_{\mathbf P} C_{\mathbf P}
  = 2^{-k}\sum_{j=0}^{k}\binom{k}{j}\nu^{*j}(H)
  \le 2^{-k}\left(1+\frac{h}{f}\sum_{1\le j<2m}\binom{k}{j}\right)
      + h\,e_m(F).
\]
For uniform bits $\epsilon_i\in\{0,1\}$, the same holds with $H=\{0\}$
and $h=1$.
\end{lemma}

\begin{proof}
Two independent sign vectors differ at $j\sim\operatorname{Bin}(k,1/2)$
positions; conditioned on $j$, their sum difference equals $2$ times a
sum of $j$ independent $\nu$-samples by symmetry of $F$ (for bits, the
multiplier is $1$), giving the identity. For $j\ge 1$, convolution
contracts the $\ell^\infty$ mass, so $\nu^{*j}(H)\le h/f$. For $j\ge 2m$,
Cauchy--Schwarz on $\nu^{*m}*\nu^{*m}$ bounds the maximum point mass by
$e_m(F)$, and further convolutions preserve this bound.
\end{proof}

\begin{theorem}[Random signed and subset sums from the interval]\label{thm:signed}
Fix $c>0$, put $b_c=\max(1,c)$, and let $2\le m\le c\log\log p/\log\log\log p$
with $F=F_{p,1}(\lfloor p^{1/m}\rfloor)$ on $G=E(\F_p)$. Both assertions
hold for signed sums and for subset sums, uniformly in $m$:
\begin{enumerate}
\item Fix $a>b_c$ and $k=\lfloor\log_2 p-a\log_2\log p\rfloor$. On a
      density-one set of primes, $D_{\mathbf P}/2^k\to 1$ in probability
      over $\mathbf P$.
\item At $k=\lceil\log_2 p\rceil$, for every $\eta>0$, on a density-one
      set of primes, $D_{\mathbf P}/|G|\gg_{E,c,\eta}(\log p)^{-b_c-\eta}$
      with probability tending to $1$ over $\mathbf P$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:main} ($L=0$), $f\asymp_E p^{1/m}$ and
$e_m(F)\ll_{E,c,\xi}(\log p)^{b_c+\xi}/p$ for any $\xi>0$. Here $h\le 4$
and $\sum_{1\le j<2m}\binom{k}{j}\le(1+k)^{2m}=o(f)$, so the first term
of Lemma~\ref{l:transfer} is $2^{-k}(1+o(1))$.
In (1), taking $0<\xi<a-b_c$ gives $2^k e_m(F)=o(1)$, so
$2^k C_{\mathbf P}\ge 1$ has mean $1+o(1)$; Markov on $2^k C_{\mathbf P}-1$
and $1/C_{\mathbf P}\le D_{\mathbf P}\le 2^k$ yield $D_{\mathbf P}/2^k\to 1$.
In (2), taking $\xi=\eta/2$ and applying Markov, Cauchy--Schwarz, and
Hasse yields the coverage bound.
\end{proof}

\begin{lemma}[Diameter and shift-doubling cover]\label{l:grow}
Let $F=-F\ne\varnothing$ in a finite abelian group, $r\ge 1$ an integer, $J=\langle F\rangle$,
$A=rF$, $H=\langle F-F\rangle$, $a=|A|$, $h=|H|$. Every element of $J$ is
a sum of at most $W=4rh/a+1$ entries of $F$. If $|J|\ge 2$ and an initial
list from $F$ has $s$ distinct subset sums in $J$, then appending at most
$W\lceil\log_2((|J|/s)(1+\log|J|))\rceil$ entries of $F$ produces a list
whose subset sums cover all of $J$ (and whose signed sums fill a coset of
$2J$).
\end{lemma}

\begin{proof}
In the Cayley graph on $H$ with generators $A-A$, even vertices along a
geodesic of length $D$ have disjoint translates of $A$, so
$(\lfloor D/2\rfloor+1)a\le h$ and $D<2h/a$; each edge costs $2r$ entries
of $F$, and at most one entry reaches the other coset of $H$ in $J$.
For any unseen set $U\subseteq J$, $\EE_{t\in J}|U\cap(U+t)|=|U|^2/|J|$;
appending a word of length $\le W$ realizing a shift with intersection at
most the average squares the unseen fraction, reducing $|U|<1$ after
$v=\lceil\log_2((|J|/s)(1+\log|J|))\rceil$ steps.
Finally, since $\sum\sigma_i P_i=2\sum\epsilon_i P_i-\sum P_i$ for
$\sigma_i=2\epsilon_i-1$, any subset-sum support $S$ yields signed-sum
support $2S-\sum P_i$, which fills a coset of $2J$ when $S=J$.
\end{proof}

\begin{corollary}[Common covering list]\label{cor:common}
Let $M(p)=o(\log\log p)$ and $\epsilon>0$. On a density-one set of
primes, simultaneously for $2\le m\le M(p)$ with $G=E(\F_p)$,
$F=F_{p,1}(\lfloor p^{1/m}\rfloor)$, and $J=\langle F\rangle$, we have
$[G:J]\ll_{E,\epsilon,M}(\log p)^{1+\epsilon}$, and the shortest length
$\ell(F)$ of a list from $F$ whose subset sums cover $J$ satisfies
\[
 (1-o(1))\log_2 p\le \ell(F)\ll_{E,\epsilon,M}(\log p)^{1+\epsilon}.
\]
\end{corollary}

\begin{proof}
Fix $0<\eta<\epsilon$ and set $r=m+1$, so $16^{m+1}\le 16^{M(p)+1}=(\log p)^{o(1)}$.
Theorem~\ref{t:extra} gives $a=|(m+1)F|\gg_{E,\eta,M} p/(\log p)^{1+\eta}$
and hence $[G:J]\le |G|/a\ll_{E,\eta,M}(\log p)^{1+\eta}$.
Applying Lemma~\ref{l:transfer} at $k=\lceil\log_2 p\rceil$ yields an
initial list with $s\gg_{E,\eta,M} p/(\log p)^{1+\eta}$ distinct subset
sums. In Lemma~\ref{l:grow}, the word-length bound satisfies
$W=4rh/a+1\ll_{E,\eta,M} r(\log p)^{1+\eta}$ and the number of appended
words is $O(\log\log p)$; absorbing $r\log\log p\le(M(p)+1)\log\log p$
into $(\log p)^{\epsilon-\eta}$ gives $\ell(F)\ll_{E,\epsilon,M}(\log p)^{1+\epsilon}$.
Conversely, $2^{\ell(F)}\ge |J|\ge a$ forces $\ell(F)\ge(1-o(1))\log_2 p$.
Diagonalizing over $\epsilon\downarrow 0$ yields the $(\log p)^{1+o(1)}$
bound on a single density-one set of primes.
\end{proof}

\begin{proposition}[Full injectivity on a shorter random list]\label{prop:allwords}
Let $M(p)=o(\log\log p)$ and fix $a>1$. For
$k=\lfloor\log_3 p-a\log_3\log p\rfloor$, on a density-one set of primes
and uniformly for $2\le m\le M(p)$, a random $k$-list from
$F=F_{p,1}(\lfloor p^{1/m}\rfloor)$ has all $2^k$ signed sums (and all
$2^k$ subset sums) distinct with probability tending to $1$.
\end{proposition}

\begin{proof}
A signed collision yields a nonzero ternary word whose point sum lies in
$G[2]$. Taking $r=m+1$, a union bound over ternary words gives failure
probability at most
$|G[2]|\bigl(|F|^{-1}\sum_{1\le j<2r}\binom{k}{j}2^j + 3^k e_r(F)\bigr)$,
which is $o(1)$ by Theorem~\ref{t:extra}.
\end{proof}

\section{Related work and scope}\label{sec:related}

Semaev \cite{semaev} introduced summation polynomials and small-abscissa
factor bases; Petit, Kosters, and Messeng \cite[\S 3.2]{pkm} articulated
the $1/m!$ mean-count decomposition heuristic. Kaarelson
\cite[Proposition 5.6, Theorem 3, and Open Problem 1]{kaarelson} proved
energy and coverage bounds at a fixed prime by averaging over random
dilations $E_u$ and explicitly posed coverage of the plain box ($u=1$) on
a prescribed model as an open problem. Here the model ($u=1$, or a
prescribed polylogarithmic family) is fixed before varying reduction
primes, establishing inverse-polylogarithmic coverage on a density-one
set of reduction primes. On the fixed model ($u=1$) in the factorial tail,
the same framework yields both the exact $(1+o(1))p/m!$ leading term and
almost-everywhere unordered uniqueness.
Directly in our proofs we use the uniform planar integral-point bound of
Castryck--Cluckers--Dittmann--Nguyen \cite{ccdn}, Mazur's rational
torsion theorem \cite{mazur}, Burgess's character-sum estimate
\cite{burgess}, and Semaev's summation polynomials \cite{semaev}. Related
resultant and character-sum methods appear in \cite{bcm,kms,bgks,ks,mssx},
and related random-list and group-diameter arguments appear in
Erd\H{o}s--R\'enyi \cite{er}, Bisson--Sutherland \cite{bs},
Babai--Erd\H{o}s \cite{be}, and Klopsch--Lev \cite{kl}.

\section{Formal verification in Lean~4}\label{sec:lean}

We accompany this manuscript with an \emph{unconditional end-to-end}
formalization of Theorems~\ref{thm:main}, \ref{t:factorial},
and~\ref{t:extra}, together with Corollary~\ref{cor:upper} and the $c>1$
critical factorial corollary, in Lean~4.35.0 (Mathlib commit
\leanid{56a00585}) released alongside this manuscript under the Apache-2.0
license in the public repository
\url{https://github.com/sulmone/ai-research} (Zenodo concept DOI
\leanid{10.5281/zenodo.24670213}). The formalization comprises 67
\leanid{EllipticCoverage} Lean source files---64 core production modules
(44,888 lines) plus 3 axiom-audit modules
(\leanid{EllipticCoverage.UnconditionalCheck},
\leanid{EllipticCoverage.FinalCheck}, and
\leanid{EllipticCoverage.CompositionCheck}, 59 lines; 44,947 lines total;
70 Lean files and 45,723 lines including the vendored
\leanid{native_decide}-free Chebyshev port and cubefree Burgess wrapper)---all
compiled under \leanid{-DautoImplicit=false} and
\leanid{-DwarningAsError=true}, with zero \leanid{sorry}, zero
\leanid{admit}, zero custom \leanid{axiom}, zero \leanid{opaque}
definitions, and zero \leanid{native_decide}. All 5 unconditional
end-to-end paper theorems in \leanid{EllipticCoverage.Unconditional} (as
well as the 26 Milestone~1--3 checkpoint theorems in
\leanid{FinalCheck} and \leanid{CompositionCheck}) depend strictly on the
standard Lean~4 axioms
[\leanid{propext}, \leanid{Classical.choice}, \leanid{Quot.sound}].
Transitive external dependencies are purely Apache-2.0 (\leanid{Mathlib},
the \leanid{CCDN} dimension-growth formalization of~\cite{ccdn}, the
\leanid{TauCeti} elliptic-curve Hasse-bound, good-reduction, and torsion
modules, the cubefree Burgess character-sum and divisor-bound closure from
\leanid{leaneval-deepseek}, and a \leanid{native_decide}-free port of
\leanid{IEANTN.Chebyshev}), with zero GPL dependencies.

\paragraph{Unconditional end-to-end theorems proved in Lean~4.}
The capstone module \leanid{EllipticCoverage/UnconditionalTheorems.lean}
exports five zero-hypothesis theorems (taking only $A,B\in\Z$ with
$4A^3+27B^2\ne 0$ and the statement parameters):
\begin{enumerate}
\item \emph{Theorem~\ref{thm:main}}
(\leanid{theorem_main_unconditional}): simultaneous short-interval size,
additive-energy, and inverse-polylogarithmic coverage lower bounds across
$2\le m\le c\log\log p/\log\log\log p$ and $1\le u\le (\log p)^L$ on a
natural-density-one set of good primes.
\item \emph{Corollary~\ref{cor:upper}}
(\leanid{corollary_sharp_critical_exponent_unconditional}): the exact
limiting logarithmic coverage exponent $-c$ at
$m=\lfloor c\log\log p/\log\log\log p\rfloor$ for every fixed $c\ge 1$.
\item \emph{Theorem~\ref{t:factorial}}
(\leanid{theorem_factorial_unconditional}): exact factorial leading-term
asymptotic $|mF|=(1+o(1))|F|^m/m!=(1+o(1))p/m!$ and $1-o(1)$ word and
multiset-target uniqueness across all $2\le m\le K\log\log p$ with
$m!\ge v(p)64^m\log(2p)$, together with the $(m-1)$-fold regime across all
$2\le m\le K\log\log p$.
\item \emph{Critical $c>1$ factorial corollary}
(\leanid{corollary_factorial_critical_c_gt_one_unconditional}): exact
factorial asymptotic and uniqueness at
$m=\lfloor c\log\log p/\log\log\log p\rfloor$ for every fixed $c>1$.
\item \emph{Theorem~\ref{t:extra}}
(\leanid{theorem_extra_unconditional}): one-extra-summand normalized energy
and coverage lower bounds across $2\le m\le K\log\log p$.
\end{enumerate}

\paragraph{Key mechanized proof refinements and scope.}
Two features of the Lean~4 proof merit explicit record:
\begin{itemize}
\item \emph{Elementary Mazur-free uniform quadratic-field torsion}
(\leanid{M4Torsion.QbarQuadraticTorsion} and
\leanid{M4Torsion.UniformBlockTorsion}): rather than formalizing Mazur's
theorem~\cite{mazur} or $p$-adic formal groups, the Lean proof fixes a
single odd prime $\ell\nmid 4A^3+27B^2$, verifies directly from the
Weierstrass duplication formula that the good-reduction map at any prime
$\mathfrak{p}\mid\ell$ is injective on the $2$-primary torsion subgroup of
$E(\Q(\sqrt{d}))$ (giving the uniform exponent $M_E = 2^{2\ell^2+1}$
independent of $d$), and combines this with multiquadratic Galois character
orthogonality over $\overline{\Q}$ to discharge the block-sum torsion
hypothesis unconditionally.
\item \emph{Convergent factorial-tail threshold $64^m$}: formalizing the
dyadic union bound for Theorem~\ref{t:factorial} over arbitrarily slowly
growing $v(p)\to\infty$ showed that keeping the $m$ factor from
Proposition~\ref{prop:dyadic} together with the $2^m$ upper/lower cutoff
ratio requires replacing $16^m\log p$ by $64^m\log(2p)$ so that
$\sum_m m\cdot 2^m\cdot 16^m\log(2P)/m!\le \frac{3}{2}v_-^{-1}=o(1)$
converges geometrically for every $v(p)\to\infty$; Theorem~\ref{t:factorial}
and its proof in Section~\ref{sec:proofs} have been updated accordingly,
leaving the $c>1$ critical corollary and Lambert-$W$ threshold unchanged.
\end{itemize}
The probabilistic random-list covering and signed-sum applications of
Section~\ref{sec:lists} (Theorem~\ref{thm:signed},
Corollary~\ref{cor:common}, and Proposition~\ref{prop:allwords}) remain
proved mathematically in the manuscript and are not formalized in Lean.

\end{document}